\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,enumitem,microtype}
\usepackage{xcolor}
\usepackage[colorlinks,allcolors=black,urlcolor=blue!70!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem*{question}{Open questions}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\cc}[1]{\binom{#1}{2}}
\newcommand{\by}{\times}
\title{When is the simple bound exact?\\ The box problem on small, thin and tall blocks}
\author{Robert Foster}
\date{28 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $F(a,b,c)$ be the largest number of cells of an $a\by b\by c$ block that can be filled so that no $2\by2\by2$ box, whose coordinates need not be consecutive, has all eight corners filled. This is the three-dimensional Zarankiewicz problem with box size two. Simple double counting gives upper bounds for $F$, and we ask when they are exact. We determine $F$ for every block with all sides at most $6$, except the $6\by6\by6$ cube, for which we show $144\le F(6,6,6)\le146$. We prove that the basic bound $F(a,b,c)\le bc+\cc a z(b,c)$ of Mulrenin and Nagle is attained if and only if there are $\cc a$ pairwise disjoint extremal rectangle-free sets in the $b\by c$ grid. It follows that $F(a,q^2,q^2+q)=q^2(q^2+q)+\cc a q^2(q+1)$ for every prime power $q\ge\cc a$. For tall blocks on a fixed base we characterise when the corresponding bound is attained, and we give exact formulas for seven small bases on which it is not. These general theorems are formally verified in Lean~4. Most of the small values are also verified in Lean, and five rest on computer searches by at least two separately written programs.
\end{abstract}

\section{Introduction}

Take a block of $a\by b\by c$ cells and fill some of them. A \emph{box} is given by two different values of each of the three coordinates; its corners are the eight resulting cells. The two values need not be neighbours. A filled set is \emph{box-free} if no box has all eight corners filled. Let $F(a,b,c)$ be the largest size of a box-free set. The value does not depend on the order of $a,b,c$.

In the language of hypergraphs, $F(a,b,c)$ is the largest number of edges of a $3$-partite $3$-uniform hypergraph with parts of sizes $a,b,c$ and no copy of $K^{(3)}_{2,2,2}$. The flat version of the question asks for $z(b,c)$, the largest number of cells of a $b\by c$ grid with no filled rectangle, that is, no two rows and two columns with all four crossings filled. This is Zarankiewicz's problem~\cite{Zar} for $K_{2,2}$.

Erd\H{o}s~\cite{Erd} proved $F(n,n,n)=O(n^{11/4})$ in 1964. The best lower bound was $\Omega(n^{8/3})$, by Katz, Krop and Maggioni~\cite{KKM}, until a recent preprint of Menezes~\cite{Men1} announced a construction that matches the exponent $11/4$. See~\cite{CPZ,Men2,DM} for related work in more dimensions. Much less is known about exact values. Mulrenin and Nagle~\cite{MN} extended a theorem of \v{C}ul\'ik~\cite{Cul} from flat grids to any number of dimensions and found exact values when the sides grow quickly. In three dimensions, with $a\le b\le c$, their condition is $b\ge2\cc a+4$ and $c\ge2\cc b+4$. We have found no table of exact values for blocks whose sides are close to each other.

\subsection*{Results}

Our starting point is the inequality
\begin{equation}\label{basic}
F(a,b,c)\le bc+\cc a\,z(b,c),
\end{equation}
which is Theorem~1.2 of~\cite{MN} in our case. Its proof is a short double count. The same idea gives a family of bounds (Section~\ref{sec:bounds}), and the theme of this paper is the question when such simple bounds are exact.

\begin{theorem}[small blocks]\label{thm:small}
The values of $F(a,b,c)$ for $3\le a\le b\le c\le6$ are those in Table~\ref{tab:main}, where only $F(6,6,6)$ is left open, with $144\le F(6,6,6)\le146$. Moreover $F(4,4,7)=80$, $F(4,5,7)=97$ and $F(5,5,7)=119$.
\end{theorem}

If a side is $1$ or $2$ the answer is immediate: $F(1,b,c)=bc$ and $F(2,b,c)=bc+z(b,c)$. So $F$ is now known for all blocks with sides at most $6$ except the cube of side $6$.

\begin{theorem}[thin blocks]\label{thm:iff}
Let $a\ge1$ and let $z=z(b,c)$. Then $F(a,b,c)=bc+\cc a z$ if and only if the $b\by c$ grid contains $\cc a$ pairwise disjoint rectangle-free sets with $z$ cells each.
\end{theorem}

\begin{theorem}\label{thm:thin}
Let $q$ be a prime power and let $a\ge1$ with $\cc a\le q$. Then
\[F(a,\,q^2,\,q^2+q)=q^2(q^2+q)+\cc a\,q^2(q+1).\]
\end{theorem}

For example $F(3,9,12)=216$, $F(3,16,20)=560$ and $F(4,49,56)=5096$. These blocks lie outside the range of~\cite{MN}, because there the longest side must be larger than the square of the middle side minus the middle side. The construction of a dense block from disjoint extremal layers is already used in~\cite{MN}, where the disjoint layers come from Baranyai's theorem. Here they come from translates of an affine plane.

For tall blocks we fix the base $a\by b$ and let the height $c$ grow. Counting by layers gives (Section~\ref{sec:tall})
\begin{equation}\label{tall}
F(a,b,c)\le c\,z(a,b)+\cc a\cc b .
\end{equation}

\begin{theorem}[tall blocks]\label{thm:tall}
Let $a,b\ge2$ and $c\ge\cc a\cc b$. Equality holds in \eqref{tall} if and only if some set of $z(a,b)+1$ cells of the $a\by b$ grid contains exactly one filled rectangle.
\end{theorem}

\begin{theorem}\label{thm:seven}
On the following seven bases equality in \eqref{tall} fails for all $c\ge\cc a\cc b$, and the exact values are
\begin{center}
\begin{tabular}{lll@{\qquad\qquad}lll}\toprule
Base & $F(a,b,c)$ & for & Base & $F(a,b,c)$ & for\\\midrule
$3\by3$ & $6c+4$ & $c\ge3$ & $6\by6$ & $16c+150$ & $c\ge75$\\
$4\by4$ & $9c+18$ & $c\ge8$ & $6\by7$ & $18c+157$ & $c\ge69$\\
$4\by6$ & $12c+45$ & $c\ge40$ & $7\by7$ & $21c+147$ & $c\ge21$\\
$5\by6$ & $14c+75$ & $c\ge70$ & & &\\\bottomrule
\end{tabular}
\end{center}
\end{theorem}

These seven are the only bases with both sides from $2$ to $7$ on which \eqref{tall} is not attained for tall blocks (Remark~\ref{rem:seven}). The heights are those of our examples, and we do not claim that they are smallest possible.

We have not found Theorems~\ref{thm:small} to~\ref{thm:seven} in the literature. The arguments for Theorems~\ref{thm:iff} to~\ref{thm:tall} are short, and they may be known to experts. Section~\ref{sec:check} explains what was verified by computer and how, and Section~\ref{sec:ai} states how AI systems were used in this work.

\section{Simple bounds}\label{sec:bounds}

Write cells as $(x,p)$ with $x\in\{1,\dots,a\}$ and $p$ a position in the $b\by c$ grid. For a box-free set $S$ let $S_x$ be the set of positions $p$ with $(x,p)\in S$, and let $t_p$ be the number of $x$ with $(x,p)\in S$. We use one elementary inequality: for integers $t\ge0$ and $k\ge1$,
\begin{equation}\label{tangent}
kt\le\cc t+\cc{k+1},\qquad\text{with equality exactly when } t\in\{k,k+1\}.
\end{equation}
Indeed the difference of the two sides is $\frac12(t-k)(t-k-1)$.

\begin{proposition}[pair bound]\label{prop:pair}
For every $k\ge1$,
\[k\,F(a,b,c)\le\cc{k+1}bc+\cc a z(b,c).\]
Equality holds for a box-free set $S$ exactly when every $t_p$ is $k$ or $k+1$ and every two sets $S_x,S_y$ with $x\neq y$ have exactly $z(b,c)$ common positions.
\end{proposition}
\begin{proof}
For $x\ne y$ the set $S_x\cap S_y$ contains no filled rectangle, because such a rectangle in both layers would be a box. So $|S_x\cap S_y|\le z(b,c)$. Counting the pairs of filled cells with the same $p$ in two ways gives $\sum_p\cc{t_p}=\sum_{x<y}|S_x\cap S_y|\le\cc a z(b,c)$. Now sum \eqref{tangent} over all $bc$ positions~$p$.
\end{proof}

For $k=1$ this is \eqref{basic}. Larger $k$ uses only that the $t_p$ are whole numbers, which is a standard refinement, but on small blocks it makes a large difference: for $4\by5\by7$ the case $k=1$ gives $125$ and the case $k=2$ gives the exact value $97$.

For the second bound view the block as $c$ layers, each a subset of the $a\by b$ grid. For a set $A$ in this grid let $r(A)$ be the number of filled rectangles. A rectangle filled in two layers would be a box. So for the layers $A_1,\dots,A_c$ of a box-free set
\begin{equation}\label{once}
r(A_1)+\dots+r(A_c)\le\cc a\cc b .
\end{equation}

\begin{proposition}[layer bound]\label{prop:layer}
For every $A$ in the $a\by b$ grid and all $k,u\ge1$,
\begin{equation}\label{onelayer}
ku\,|A|\le r(A)+\cc a\cc{u+1}+u\,b\cc{k+1}.
\end{equation}
Consequently $ku\,F(a,b,c)\le c\bigl(\cc a\cc{u+1}+u\,b\cc{k+1}\bigr)+\cc a\cc b$.
\end{proposition}
\begin{proof}
Let $s_y$ be the number of filled cells in column $y$, and for a pair $P$ of rows let $d_P$ be the number of columns in which both rows of $P$ are filled. Then $\sum_y\cc{s_y}=\sum_Pd_P$ and $\sum_P\cc{d_P}=r(A)$. By \eqref{tangent}, $k|A|\le\sum_Pd_P+b\cc{k+1}$ and $u\sum_Pd_P\le r(A)+\cc a\cc{u+1}$. Combine these, and then sum over the layers and use \eqref{once}.
\end{proof}

\begin{proposition}[averaging]\label{prop:avg}
For $c\ge3$, $F(a,b,c)\le\bigl\lfloor\frac{c}{c-1}F(a,b,c-1)\bigr\rfloor$.
\end{proposition}
\begin{proof}
Remove each of the $c$ layers in turn. Every filled cell survives $c-1$ times.
\end{proof}

Propositions~\ref{prop:pair}, \ref{prop:layer} and~\ref{prop:avg} can be used in all three directions of the block. We call the smallest bound that they give, with the exact values of smaller blocks as input for the averaging, the \emph{simple bound}.

\section{Small blocks}\label{sec:small}

Table~\ref{tab:main} compares the simple bound with the exact value. The values of $z$ needed are classical (Guy~\cite{Guy} has a table, which lists $z+1$), and we recomputed them: $z(3,c)=c+3$ for $3\le c\le6$, $z(4,4)=9$, $z(4,5)=10$, $z(4,6)=12$, $z(4,7)=13$, $z(5,5)=12$, $z(5,6)=14$, $z(5,7)=15$, $z(6,6)=16$.

\begin{table}[t]\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcclc@{\hspace{1.6em}}lcclc@{}}\toprule
Block & $F$ & Bound & Source & & Block & $F$ & Bound & Source &\\\midrule
$3\by3\by3$ & 22 & 22 & P, $k=2$ & L & $4\by4\by6$ & 70 & 70 & A, from $3\by4\by6$ & L\\
$3\by3\by4$ & 28 & 28 & P, $k=2$ & L & $4\by5\by5$ & 72 & 73 & P, $k=2$ & L\\
$3\by3\by5$ & 34 & 34 & P, $k=2$ & L & $4\by5\by6$ & 85 & 86 & A, from $3\by5\by6$ & L\\
$3\by3\by6$ & 40 & 40 & P, $k=2$ & L & $4\by6\by6$ & 100 & 102 & P, $k=2$ & C\\
$3\by4\by4$ & 37 & 37 & P, $k=2$ & L & $5\by5\by5$ & 88 & 90 & P, $k=3$ & C\\
$3\by4\by5$ & 45 & 45 & P, $k=2$ & L & $5\by5\by6$ & 104 & 105 & A, from $5\by5\by5$ & C\\
$3\by4\by6$ & 53 & 53 & A, from $3\by3\by6$ & L & $5\by6\by6$ & 122 & 124 & A, from $5\by5\by6$ & C\\
$3\by5\by5$ & 55 & 55 & P, $k=2$ & L & $6\by6\by6$ & $144$ to $146$ & 146 & A, from $5\by6\by6$ & open\\
$3\by5\by6$ & 65 & 66 & P, $k=2$ & L & $4\by4\by7$ & 80 & 81 & P, $k=2$ & L\\
$3\by6\by6$ & 78 & 78 & P, $k=2$ & L & $4\by5\by7$ & 97 & 97 & P, $k=2$ & L\\
$4\by4\by4$ & 49 & 49 & A, from $3\by4\by4$ & L & $5\by5\by7$ & 119 & 120 & P, $k=3$ & C\\
$4\by4\by5$ & 60 & 60 & P, $k=2$ & L & & & & &\\\bottomrule\end{tabular}
\caption{Exact values and the simple bound. Source: P is the pair bound (Proposition~\ref{prop:pair}), L the layer bound (Proposition~\ref{prop:layer}), A averaging (Proposition~\ref{prop:avg}). Last column: L means that the exact value is proved in Lean, and C that the upper bound rests on computer searches.}\label{tab:main}
\end{table}

The lower bounds are the explicit examples in the appendix. For $3\by3\by c$ see Theorem~\ref{thm:seven}. In all other rows of the table where the two columns agree, nothing more is needed. The entries of the column ``source'' say which proposition gives the bound: P for the pair bound with its $k$, and A for averaging from the block named. The rest of this section treats the rows where the simple bound is not attained.

\subsection*{The block $3\by5\by6$}

\begin{proposition}
$F(3,5,6)\le65$.
\end{proposition}
\begin{proof}
Suppose a box-free set has $66$ cells. View it as six layers $A_1,\dots,A_6$ with three rows and five columns. Inequality \eqref{onelayer} with $k=u=2$ reads $4|A|\le r(A)+39$. Summing over the layers gives $264\le30+234$, so equality holds everywhere. Hence, in every layer, each column has $2$ or $3$ filled cells and each pair of rows has $2$ or $3$ common columns, and all $30$ rectangles are used.

In a layer, $r$ is a sum of three terms $\cc2=1$ or $\cc3=3$, so it is odd and between $3$ and $9$. From $4|A|=r+39$ we get $r\in\{5,9\}$. The six values add up to $30$, so $r=5$ in every layer.

Fix a pair $P$ of rows, and let $D_i$ be its set of common columns in layer $i$. No two columns lie together in two of the sets $D_i$, since that would be a box. So $\sum_i\cc{|D_i|}\le\cc5=10$. The three pairs of rows together give $30$, so each gives exactly $10$. As each $|D_i|$ is $2$ or $3$, exactly two of the sets have three columns and four have two. The two sets with three columns share at most one column, and there are only five columns. So they share exactly one column, which we call $y_P$, and together they cover all columns.

For a column $y$ let $n_P(y)$ be the number of sets $D_i$ containing $y$. Each of the other four columns is together with $y$ at most once, so $\sum_{i:\,y\in D_i}(|D_i|-1)\le4$. Since $y$ lies in a set with three columns, $n_P(y)\le3$, and $n_P(y_P)\le2$. But $\sum_yn_P(y)=2\cdot3+4\cdot2=14=4\cdot3+2$. So $n_P(y)=3$ for $y\ne y_P$ and $n_P(y_P)=2$.

There are three pairs of rows and five columns, so some column $y$ is different from all three $y_P$. For this column $\sum_Pn_P(y)=9$. On the other hand this sum counts, layer by layer, the pairs of filled cells in column $y$. Each layer contributes $\cc2=1$ or $\cc3=3$, an odd number, and there are six layers. So the sum is even, a contradiction.
\end{proof}

\subsection*{The blocks $4\by4\by7$, $4\by5\by5$ and $4\by5\by6$}

For these blocks a short argument leaves a small finite search, and the search was carried out inside Lean by its kernel.

\emph{$F(4,4,7)\le80$.} Suppose there are $81$ cells in seven $4\by4$ layers. By \eqref{onelayer} with $k=2$, $u=1$ we have $2|A|\le r(A)+18$, and the sum over the layers is $162\le36+126$. So $r(A)=2|A|-18$ in every layer and every rectangle is filled in some layer. With $k=u=2$ we get $4|A|\le r(A)+42$, so $|A|\le12$ and $r(A)\le6$. The seven numbers $r(A)$ are even and add up to $36$, so one of them is $6$. That layer has $12$ cells and equality for $k=u=2$, and it follows that it has exactly one empty cell in each row and each column. We may take these to be the diagonal. It remains to check that no six layers with $r(A)=2|A|-18$, sharing no filled rectangle with each other or with the first layer, use the other $30$ rectangles. There are $402$ possible layers next to the first one, and the search is short.

\emph{$F(4,5,5)\le72$.} Suppose there are $73$ cells in five $4\by5$ layers. Any four layers hold at most $F(4,4,5)=60$ and any two at most $F(2,4,5)=30$. So every layer has at least $13$ cells, and the layer sizes are $15,15,15,15,13$ or $15,15,15,14,14$. Layers with $13$ and $14$ cells have at least $5$ and $8$ filled rectangles. Among the layers with $15$ cells take one with the fewest filled rectangles. By \eqref{once} it has at most $14$. Up to permutations of rows and columns there are three such layers, and for each of them a search shows that it cannot be completed.

\emph{$F(4,5,6)\le85$.} Suppose there are $86$ cells in six $4\by5$ layers. Any five layers hold at most $72$, so every layer has at least $14$ cells. Counting the fewest rectangles that a layer of a given size can have leaves only the sizes $16,14,14,14,14,14$ and $15,15,14,14,14,14$. Now start from a layer with $14$ cells and fewest rectangles. It has at most $9$ rectangles, there are two such layers up to symmetry, and neither can be completed.

\subsection*{Values that rest on computer searches}

The upper bounds for $4\by6\by6$, $5\by5\by5$, $5\by5\by6$, $5\by5\by7$ and $5\by6\by6$ have no Lean proof. They come from exhaustive searches of the same type. The block is seen as a list of layers, no two of which share a filled rectangle. The first layer runs over representatives of the symmetry classes, the others are added in a fixed order, and a branch is cut when the rectangles still free, or the known values for fewer layers, do not allow the wanted total. Each search excludes one cell more than the value in Table~\ref{tab:main}. Each was done by at least two separately written programs that gave the same answer. The programs use the values of smaller blocks as input, so the entries are not independent of each other: for example $F(5,6,6)=122$ uses $F(5,5,6)=104$.

\subsection*{The cube of side $6$}

The example in the appendix has $144$ cells. The upper bound is averaging from $F(5,6,6)=122$, since $\frac65\cdot122<147$, so it rests on the computer searches. The layer bound with $k=4$, $u=2$ gives $F(6,6,6)\le151$, and this is verified in Lean. Twenty long runs of a simulated annealing program reached $144$ twelve times and never $145$. This is not evidence of the kind we can call a proof, and we leave the exact value open.

\section{Thin blocks}\label{sec:thin}

\begin{proof}[Proof of Theorem~\ref{thm:iff}]
Suppose that $R_{xy}$, for $1\le x<y\le a$, are pairwise disjoint rectangle-free sets with $z$ cells. At a position $p\in R_{xy}$ fill the two cells $(x,p)$ and $(y,p)$. At every other position fill one cell. For $x<y$ the common positions of $S_x$ and $S_y$ are exactly those of $R_{xy}$, because the sets are disjoint. They contain no filled rectangle, so there is no box. The number of cells is $bc+\cc a z$, which is the largest possible by~\eqref{basic}.

Conversely, let $S$ be box-free with $bc+\cc a z$ cells. By the case $k=1$ of Proposition~\ref{prop:pair}, every $t_p$ is $1$ or $2$ and every intersection $S_x\cap S_y$ with $x<y$ has $z$ cells. These intersections are rectangle-free. If a position $p$ were in two different ones, at least three layers would contain $p$, against $t_p\le2$. So they are $\cc a$ pairwise disjoint sets as required.
\end{proof}

In particular \eqref{basic} can only be attained when $\cc a z(b,c)\le bc$, that is, when the block is thin.

\begin{lemma}[K\H{o}v\'ari, S\'os and Tur\'an]\label{lem:kst}
For every integer $q\ge2$, $z(q^2,q^2+q)\le q^2(q+1)$.
\end{lemma}
\begin{proof}
Let a rectangle-free set have $s_\ell$ cells in column $\ell$, for the $q^2+q$ columns of length $q^2$. No pair of rows occurs in two columns, so $\sum_\ell\cc{s_\ell}\le\cc{q^2}$. By \eqref{tangent} with $k=q-1$, $(q-1)\sum_\ell s_\ell\le\cc{q^2}+(q^2+q)\cc q=(q-1)\,q^2(q+1)$.
\end{proof}

In~\cite{KST} the value $z(p^2,p^2+p)=p^3+p^2$ is given for primes $p$. The construction is an affine plane, and it works for prime powers.

\begin{proof}[Proof of Theorem~\ref{thm:thin}]
By Lemma~\ref{lem:kst} and Theorem~\ref{thm:iff} it is enough to find $q$ pairwise disjoint rectangle-free sets with $q^2(q+1)$ cells in the $q^2\by(q^2+q)$ grid; any $\cc a$ of them will do. Let the rows be the points $(x,y)$ of the affine plane over the field $\mathbb F_q$, and let the columns be its $q^2+q$ lines: a line $y=mx+b$ for each $m,b\in\mathbb F_q$, and a line $x=c$ for each $c\in\mathbb F_q$. For $s\in\mathbb F_q$ let $R_s$ consist of the pairs
\[\bigl((x,y),\,[y=mx+b]\bigr)\ \text{ with } y=mx+b+s,\qquad \bigl((x,y),\,[x=c]\bigr)\ \text{ with } x=c+s .\]
For fixed $s$ the map that moves every line by $s$ permutes the lines. So $R_s$ is the incidence relation of the plane with its columns in another order. It has $q$ cells in each of the $q^2+q$ columns, and it is rectangle-free because two different lines have at most one common point. Finally, a cell of $R_s$ determines $s$, as $s=y-mx-b$ or $s=x-c$. So the $q$ sets are pairwise disjoint.
\end{proof}

\section{Tall blocks}\label{sec:tall}

Let $z=z(a,b)$ and $R=\cc a\cc b$. A set of $z+j$ cells of the base has at least $j$ filled rectangles: remove one corner of each filled rectangle, and what is left is rectangle-free. With \eqref{once} this gives \eqref{tall}. Call a set of $z+1$ cells with exactly one filled rectangle a \emph{one-box set}.

\begin{proof}[Proof of Theorem~\ref{thm:tall}]
Suppose the base has a one-box set. By permuting rows and columns we get a one-box set for each of the $R$ rectangles. Give each rectangle its own layer, filled with its one-box set, and fill the other $c-R$ layers with a rectangle-free set of $z$ cells. No rectangle is filled twice, so there is no box, and the number of cells is $cz+R$.

Conversely, suppose equality holds, and let layer $i$ have $z+j_i$ cells, where $j_i$ may be negative. Then $\sum j_i=R\ge\sum r(A_i)$. Since $r(A_i)\ge\max(j_i,0)$, we have $r(A_i)=j_i$ for all $i$. As $R>0$, some layer has $j=j_i\ge1$. Remove one corner from each of $j-1$ of its filled rectangles. At least $z+1$ cells remain, and at most one filled rectangle. There is at least one, because more than $z$ cells remain. If more than $z+1$ cells remained, removing a corner of that rectangle would leave a rectangle-free set with more than $z$ cells. So exactly $z+1$ cells remain, and they form a one-box set.
\end{proof}

When $b>\cc a$ a one-box set exists, and one gets the exact formula $F(a,b,c)=c\bigl(b+\cc a\bigr)+\cc a\cc b$ for $c\ge\cc a\cc b$. This formula is due to Mulrenin and Nagle~\cite{MN}. Their range of $b$ and $c$ is different, and neither range contains the other: $3\by4\by18$ is only in ours and $3\by10\by94$ only in theirs. Theorem~\ref{thm:tall} and its proof work in the same way in any number of dimensions and for any box shape. We have verified the general form in Lean.

\begin{proof}[Proof of Theorem~\ref{thm:seven}]
\emph{Upper bounds.} For all bases except $6\by6$ use Proposition~\ref{prop:layer} with $u=1$, with $k=3$ for $7\by7$ and $k=2$ for the others, and round down. For example, on the base $6\by7$ we get $2F\le36c+315$.

For $6\by6$ we show that every layer satisfies
\begin{equation}\label{six}
3|A|\le48+2r(A).
\end{equation}
Then summing over the layers gives $3F\le48c+450$. Write $r=r(A)$. By \eqref{onelayer} with $u=1$ and $k=3$, $k=2$ we have $3|A|\le51+r$ and $2|A|\le33+r$. The first gives \eqref{six} for $r\ge3$. The second gives $|A|\le17$ for $r=2$ and $|A|\le16$ for $r=0$, which is enough. For $r=1$ it gives $|A|\le17$, and we must exclude $|A|=17$. In that case there is equality for $k=2$, so every column has $2$ or $3$ filled cells and every two rows have $1$ or $2$ common columns. As $17=5\cdot3+2$, exactly one column has $2$ cells. As $r=1$, exactly one pair of rows has $2$ common columns. Let $x$ be one of the four rows outside that pair. It has one common column with each of the other five rows. So the columns filled in row $x$ contain exactly five other filled cells. A column with $3$ cells contributes two of them, and five is odd, so $x$ is filled in the short column. This holds for four rows, but the short column has only two filled cells.

\emph{Examples.} For each base we have a box-free block of the smallest height in the table with the stated number of cells, and a rectangle-free layer with $6,9,12,14,16,18,21$ cells, respectively. Copies of this layer can be added without creating a box. The examples were found by computer and are part of the Lean files. For these bases the values are smaller than \eqref{tall}.
\end{proof}

\begin{remark}\label{rem:seven}
Every other base with $2\le a\le b\le7$ has a one-box set. For $b>\cc a$ this was said above. The remaining bases are $4\by5$, $5\by5$ and $5\by7$, with $z=10,12,15$, and there a small program finds sets of $11$, $13$ and $16$ cells with exactly one filled rectangle. This remark is not part of the Lean files.
\end{remark}

\section{What was verified, and how}\label{sec:check}

\paragraph{Lean.} The following are proved in Lean~4~\cite{Lean} with its library Mathlib~\cite{Mathlib}: Theorems~\ref{thm:iff}, \ref{thm:thin}, \ref{thm:tall} and the values in Theorem~\ref{thm:seven}; the values marked L in Table~\ref{tab:main}; and $F(6,6,6)\le151$. The proofs depend only on the three standard axioms of Lean (propositional extensionality, choice, and soundness of quotients). In particular the finite searches are evaluated by the Lean kernel, and no external program is trusted. The statements are written directly in terms of finite sets of triples, so that a reader can check that they say what this paper says. The files, the search programs and their complete output are available at \url{https://github.com/capnrob97/erdos-box-exact-values} (version~1.0). The same proofs, packaged as separate theorems and with a few finite checks cut into smaller steps, are on the platform prove2.me; Table~\ref{tab:lean} has a link for each result.

\begin{table}[htbp]\centering\footnotesize
\begin{tabular}{llll}\toprule
Result & Lean theorem & Result & Lean theorem\\\midrule
Theorem~\ref{thm:iff} & \href{https://prove2.me/theorems/bbc1fff8-9c2f-5f24-9bd0-a1fcff0ab561}{\texttt{Thin.exact\_iff\_packing}} & $F(3,4,4)=37$ & \href{https://prove2.me/theorems/4bb387a4-7d67-5be1-93f9-91694f46d93c}{\texttt{Mid.sizes3\_3\_4\_4}}\\
Theorem~\ref{thm:thin} & \href{https://prove2.me/theorems/ce6e5384-1839-511f-b38b-546e75222207}{\texttt{Thin.thin\_formula}} & $F(3,4,5)=45$ & \href{https://prove2.me/theorems/ae1c10d8-54eb-5b86-9c48-acd7371b9aac}{\texttt{Mid.sizes3\_3\_4\_5}}\\
Theorem~\ref{thm:tall}, any dimension & \href{https://prove2.me/theorems/af6d87ed-6a6a-504a-bd46-088f3571ba05}{\texttt{isGreatest\_layers\_iff}} & $F(3,4,6)=53$ & \href{https://prove2.me/theorems/4634fe50-036e-5cbe-b4c5-837976bc2549}{\texttt{Mid.sizes3\_3\_4\_6}}\\
Bound \eqref{tall}, any dimension & \href{https://prove2.me/theorems/bb873e2e-0096-507b-95dd-1f2e22cb4898}{\texttt{card\_le\_layers}} & $F(3,5,5)=55$ & \href{https://prove2.me/theorems/49b22bd0-d18c-5768-b47b-815f7d5ff731}{\texttt{Mid.sizes3\_3\_5\_5}}\\
Formula for $b>\cc a$ & \href{https://prove2.me/theorems/494f445b-c68c-5ff7-a431-da41d4e2ec7a}{\texttt{isGreatest\_sizes3}} & $F(3,5,6)=65$ & \href{https://prove2.me/theorems/ad1be190-ca65-52a3-8b4b-79e9ba1c2c79}{\texttt{Mid.sizes3\_3\_5\_6}}\\
The same, any dimension & \href{https://prove2.me/theorems/8e21d007-c05b-563e-9aa9-004e29968817}{\texttt{isGreatest\_formula}} & $F(3,6,6)=78$ & \href{https://prove2.me/theorems/1241eca7-d5d6-52c2-b2b3-7da3e0a48882}{\texttt{Mid.sizes3\_3\_6\_6}}\\
Its upper bound & \href{https://prove2.me/theorems/ade4d9a5-575e-5e96-8211-3d2881a46038}{\texttt{card\_le\_formula}} & $F(4,4,4)=49$ & \href{https://prove2.me/theorems/aee42225-e6b8-52f2-9772-31f1beaaa4f6}{\texttt{Mid.sizes3\_4\_4\_4}}\\
$F(3,4,18)=144$ & \href{https://prove2.me/theorems/1293057f-a4c3-55e6-880a-a79b96f736b8}{\texttt{sizes3\_3\_4\_18}} & $F(4,4,5)=60$ & \href{https://prove2.me/theorems/8710d63e-c742-5a42-9c11-9c499fbbde56}{\texttt{Mid.sizes3\_4\_4\_5}}\\
Theorem~\ref{thm:seven}, base $3\by3$ & \href{https://prove2.me/theorems/21e1a347-d52c-5b68-8536-4a633beb4007}{\texttt{Small.sizes3\_3\_3}} & $F(4,4,6)=70$ & \href{https://prove2.me/theorems/5d83ff33-38f0-5a62-8cb0-addf20d2f170}{\texttt{Mid.sizes3\_4\_4\_6}}\\
Theorem~\ref{thm:seven}, base $4\by4$ & \href{https://prove2.me/theorems/6d439ed1-b171-5f2f-9aad-947bba848d28}{\texttt{Small.sizes3\_4\_4}} & $F(4,4,7)=80$ & \href{https://prove2.me/theorems/fa84f630-8c02-5d62-a01d-7ac9e50b7f04}{\texttt{Mid.sizes3\_4\_4\_7}}\\
Theorem~\ref{thm:seven}, base $4\by6$ & \href{https://prove2.me/theorems/1ea12c08-1a0e-5f34-9af5-5c3c51105bcc}{\texttt{Bases.sizes3\_4\_6}} & $F(4,5,5)=72$ & \href{https://prove2.me/theorems/66dc0132-7517-558c-9437-79bac30c56d6}{\texttt{Mid.sizes3\_4\_5\_5}}\\
Theorem~\ref{thm:seven}, base $5\by6$ & \href{https://prove2.me/theorems/33bb0506-d222-5ae4-ab14-8301ce1faa0f}{\texttt{Bases.sizes3\_5\_6}} & $F(4,5,6)=85$ & \href{https://prove2.me/theorems/b2b5d039-7baa-57e9-a19b-e685585cfd56}{\texttt{Mid.sizes3\_4\_5\_6}}\\
Theorem~\ref{thm:seven}, base $6\by6$ & \href{https://prove2.me/theorems/f64b4b4a-4435-5ae9-a367-1caef990759d}{\texttt{Six.sizes3\_6\_6}} & $F(4,5,7)=97$ & \href{https://prove2.me/theorems/0e88017e-8120-5b64-af8c-8d8979068f16}{\texttt{Thin.sizes3\_4\_5\_7}}\\
Theorem~\ref{thm:seven}, base $6\by7$ & \href{https://prove2.me/theorems/5f44ac81-6c0f-5d98-82fe-26e2de142887}{\texttt{Bases.sizes3\_6\_7}} & $F(6,6,6)\le151$ & \href{https://prove2.me/theorems/e3d28215-cf1d-5c1e-ba3c-9777b2df9f84}{\texttt{Mid.lim\_6\_6\_6}}\\
Theorem~\ref{thm:seven}, base $7\by7$ & \href{https://prove2.me/theorems/39dc49f1-6adb-58f0-a19f-4de2add136a6}{\texttt{Bases.sizes3\_7\_7}} & &\\
\bottomrule
\end{tabular}
\caption{The results proved in Lean. Each name is a link to the theorem on prove2.me. All names start with \texttt{TallBox}.}\label{tab:lean}
\end{table}

\paragraph{Searches.} The values marked C in Table~\ref{tab:main} rest on the searches described in Section~\ref{sec:small}. For each of the five blocks we ran two programs, one written by Claude and one by Bonnie (see Section~\ref{sec:ai}). They differ in the order of the work and in the pruning, and they agree. Each run finished all first layers. An earlier program for $5\by5\by5$, which works with the common cells of pairs of layers, gave the same answer. As a control, the programs were also run on smaller blocks with known values, where they must find an example at the exact value and none above it.

\paragraph{Examples.} All example blocks in the appendix were checked by a short separate program that tests every pair of rows and columns.

\paragraph{What could still be wrong.} Lean verifies proofs, not the meaning of definitions. The searches could contain an error that all programs share, for instance in the common idea of the pruning. And although we searched for earlier work, some of the results may be known.

\section{Use of AI systems}\label{sec:ai}

AI systems did most of the technical work in this paper, and we want to say this plainly. Claude (Anthropic) proposed the questions, found most of the arguments and examples, wrote search programs, the Lean statements and the finite checks in Lean, planned the formal proofs, checked the results and drafted this text. Clyde, a local agent (OpenClaw with the model Qwen4-35B-A3B), wrote most of the other Lean proofs. For part of the work it had detailed instructions, and for the later part, including Theorems~\ref{thm:iff} and~\ref{thm:thin}, only statements, ideas and hints. Bonnie, a second local agent (Hermes Agent with qwen3.6 27B), wrote one of the two search programs, cut some of the largest finite checks in Lean into smaller parts, and found and checked the example for $3\by4\by6$ in Lean. The author directed the work, takes full responsibility for the content, and is not a professional mathematician. No mathematician has reviewed the work so far.

\begin{question}
What is $F(6,6,6)$? Is there a proof of $F(5,5,5)=88$ that a person can check? In Table~\ref{tab:main} the exact value is never more than $2$ below the simple bound. How large can this gap become? For which $b,c$ do $\cc a$ disjoint extremal rectangle-free sets exist, beyond the affine planes?
\end{question}

\appendix
\section{Example blocks}
For each block $a\by b\by c$ below we list its $c$ layers as numbers. The cell $(x,y,w)$, with $0\le x<a$, $0\le y<b$ and $0\le w<c$, is filled when the binary digit of weight $2^{bx+y}$ in the $w$-th number is $1$. Each block is box-free and has the number of cells stated in Table~\ref{tab:main}; for the cube of side $6$ this is $144$. The examples in the Lean files may be different ones. For $3\by3\by3$ take the layers $383,478,499$ ($22$ cells), and for larger heights add copies of the layer $238$, which has six cells and no filled rectangle.

{\small\noindent\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.82\textwidth}@{}}\toprule Block & Layers\\\midrule
$3\by4\by4$ & 3581, 2942, 3767, 2027\\
$3\by4\by5$ & 3835, 3454, 2941, 1999, 3030\\
$3\by4\by6$ & 3053, 1982, 2011, 3707, 3559, 3197\\
$3\by5\by5$ & 16183, 22491, 31163, 24060, 27623\\
$3\by5\by6$ & 23998, 30969, 27375, 30675, 16253, 12183\\
$3\by6\by6$ & 178103, 211933, 257623, 65402, 248315, 130477\\
$4\by4\by4$ & 32254, 49003, 57015, 59325\\
$4\by4\by5$ & 32475, 32190, 56295, 47085, 60285\\
$4\by4\by6$ & 32475, 31725, 48510, 55102, 60855, 55019\\
$4\by4\by7$ & 15797, 44669, 56190, 59355, 32235, 57015, 46061\\
$4\by5\by5$ & 457587, 514009, 1007407, 900860, 714238\\
$4\by5\by6$ & 783215, 835539, 522937, 945902, 908734, 484853\\
$4\by5\by7$ & 260981, 630718, 480987, 1011373, 957915, 997223, 716030\\
$4\by6\by6$ & 15398775, 4054270, 14532525, 8096501, 16212955, 9395995\\
$5\by5\by5$ & 32323383, 24817613, 30891515, 12514942, 20315047\\
$5\by5\by6$ & 20660028, 22953691, 31706989, 31905019, 22537694, 16645047\\
$5\by5\by7$ & 14119675, 30109615, 15441722, 8318422, 32888181, 20896591, 27082492\\
$5\by6\by6$ & 502463923, 978834422, 401193453, 783236958, 970778351, 926850732\\
$6\by6\by6$ & 16876945331, 66335861143, 58378876794, 25431856878, 63002627421, 49230592764\\
\bottomrule\end{tabular}}
\end{document}